\documentclass[10pt]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage[margin=1in]{geometry}
\usepackage{xurl}
\usepackage[hidelinks,breaklinks=true]{hyperref}

\hypersetup{
  pdftitle={Unconditional Impossibility of Consistent and Everywhere-Nontrivial Goodness-of-Fit Testing for the Husler-Reiss Domain of Attraction},
  pdfauthor={Samuil Petkov}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\N}{\mathbb{N}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Prob}{\mathbb{P}}
\newcommand{\calD}{\mathcal{D}}
\newcommand{\calL}{\mathcal{L}}

\newcommand{\HR}{\mathrm{HR}}
\newcommand{\MDA}{\mathrm{MDA}}
\newcommand{\std}{\mathrm{std}}
\newcommand{\strict}{\mathrm{strict}}

\newcommand{\Pareto}{\mathrm{Pareto}}
\newcommand{\code}[1]{\textup{\texttt{#1}}}
\newcommand{\companionrepo}{\url{https://github.com/SamPetkov/hr-gof-lean}}
\newcommand{\hashcode}[1]{\textup{\nolinkurl{#1}}}
\newcommand{\ind}[1]{\mathbf{1}_{\{#1\}}}

\title[Impossibility of Unconstrained H\"usler--Reiss GoF Testing]{Unconditional Impossibility of Consistent and Everywhere-Nontrivial\\ Goodness-of-Fit Testing for the H\"usler--Reiss Domain of Attraction}

\author{Samuil Petkov}
\address{Department of Physics, \'Ecole normale sup\'erieure, Universit\'e PSL, Paris, France}
\email{samuil.petkov@phys.ens.psl.eu}
\date{1 December 2026}


\begin{document}

\begin{abstract}
Motivated by the open problem posed by Engelke, Lalancette, and Volgushev (\emph{Ann.\ Statist.}, 2026; \code{arXiv:2111.00840}, Section~7; restated on SolveAll as \emph{Goodness-of-fit test for the H\"usler--Reiss domain of attraction}), we prove a statistical impossibility theorem for testing membership in the $d$-variate H\"usler--Reiss max-domain of attraction $H_0 : F \in \calD_{\HR}$ against $H_1 : F \notin \calD_{\HR}$ in arbitrary dimension $d \ge 2$ without second-order regular variation or tail-bias assumptions. The impossibility theorem is Lean-verified; its sharpness is argued only in the unformalized Section~\ref{sec:complements} (analytic arguments and numerical illustrations), so we do not claim a formally verified sharp frontier. Tests under second-order conditions are not addressed here and remain open.

We prove an unconditional two-part impossibility theorem (Theorem~\ref{thm:main}) covering every significance level $\alpha \in (0, 1)$ and every sequence of Borel-measurable $[0,1]$-valued tests $\phi_n : (\R^d)^n \to [0,1]$---encompassing deterministic $\{0,1\}$ tests, randomized tests, full-sample unknown-margin tests, and oracle marginally standardized or threshold-exceedance tests based on $\{U_i : \max_j U_{i,j} > r_n\}$---that achieves pointwise asymptotic size control $\limsup_{n \to \infty} \E_{P^{\otimes n}}[\phi_n] \le \alpha$ merely on the strictly conditionally negative definite H\"usler--Reiss null laws with exact continuous standard $\Pareto(1)$ margins. First (Part~1: impossibility of consistency and uniformly nontrivial $\limsup$ power even on max-domain-of-attraction alternatives), for every $\beta > \alpha$ there exists a probability law $P$ on $\R^d$ with exact continuous $\Pareto(1)$ margins and a globally continuous max-stable limit function $G$ with unit Fr\'echet marginal limits (a genuine distribution function by Remark~\ref{rem:contG}) such that $P$ lies in both the affine and marginally standardized domains of attraction of $G$, yet outside both the affine and marginally standardized H\"usler--Reiss domains (over all weakly conditionally negative definite variogram matrices $\Gamma$), with $\limsup_{n \to \infty} \E_{P^{\otimes n}}[\phi_n] < \beta$. Second (Part~2: impossibility of everywhere-nontrivial $\liminf$ power on $H_1$), there exists an exact-$\Pareto(1)$-margin probability law $P$ outside both H\"usler--Reiss domains with $\liminf_{n \to \infty} \E_{P^{\otimes n}}[\phi_n] \le \alpha$.

Our proof introduces a unified radial-mixture family $Q_\eta = \Psi_* P_\eta$ with fixed exact $\Pareto(1)$ univariate margins blending the isotropic H\"usler--Reiss spectral law $\nu_0$ with a strictly bivariate-asymmetric log-normal spectral law $\nu_1$ constructed via signed order statistics $(Z_0, \max/\min(Z_1, Z_d))$, establishes an elementary common-minorant total-variation bound $|\E_{Q_{\eta_1}^{\otimes n}}[\phi_n] - \E_{Q_{\eta_2}^{\otimes n}}[\phi_n]| \le n/R$, proves global continuity of $G_\varepsilon$ and strict bivariate asymmetry of $V_{\nu_1}$ against asymptotic bivariate symmetry of every weakly conditionally negative definite H\"usler--Reiss exponent $V_\Gamma$, and closes both impossibility parts via dual diagonalization constructions. The proof of Theorem~\ref{thm:main}---including self-contained Borel measure theory, dyadic expectation, $O(N)$ rotational invariance of Gaussian vectors, choice-independent multivariate Gaussian distributions, and all H\"usler--Reiss domain predicates---is formalized in Lean~4 (\code{Proof.lean}, 13,111 lines, declaration \code{SolveAll.\allowbreak HuslerReissDomainGoodnessOfFit}); the author's kernel check reports dependence only on the standard axioms \code{[propext, Classical.\allowbreak choice, Quot.\allowbreak sound]}, and the Lean source is publicly available (Section~\ref{sec:lean}). In a clearly separated analytic and numerical section (Section~\ref{sec:complements}) not formalized in Lean, we argue sharpness (analytically, with numerical illustration) by exhibiting an unscaled rank-based test with non-uniform pointwise power $> \alpha$ on separated alternatives $H_1^*$, a slow null $C^*_{\mathrm{slow}} \in \calD_{\HR}^{\std}$ defeating $\sqrt{k_n}$-calibrated Cram\'er--von Mises-type tests whose critical values assume asymptotically vanishing bias, and a smooth drifting alternative $F_{\mathrm{drift}} \in H_1 \setminus H_1^*$ defeating single-threshold unscaled distance tests.
\end{abstract}

\maketitle

\section{Introduction, Definitions, and Main Impossibility Theorem}\label{sec:intro}

In high-dimensional multivariate extreme value theory, the H\"usler--Reiss family provides the canonical analogue of the Gaussian distribution for extremal graphical models~\cite{Engelke2026}. Given i.i.d.\ observations $X_1, \dots, X_n \in \R^d$ ($d \ge 2$) from a distribution $F$ with continuous univariate marginal distribution functions $F_1, \dots, F_d$, marginally standardized Pareto observations are defined by
\[
  U_{i,j} := \frac{1}{1 - F_j(X_{i,j})}, \qquad i = 1, \dots, n,\quad j = 1, \dots, d,
\]
so that each $U_{i,j} \sim \Pareto(1)$ with $\Prob(U_{i,j} > t) = t^{-1}$ for $t \ge 1$. While estimation of the H\"usler--Reiss variogram matrix $\Gamma$ and graphical structure recovery under second-order tail convergence assumptions have advanced rapidly~\cite{Engelke2026,Hentschel2024,Engelke2024,Hentschel2026,Hu2026}, Engelke, Lalancette, and Volgushev~\cite[Section~7]{Engelke2026} explicitly noted that no principled goodness-of-fit test for membership in the H\"usler--Reiss max-domain of attraction was known there and posed its construction as an important open problem.

Existing goodness-of-fit tests in multivariate extreme value theory address strictly narrower regimes: testing parametric families of \emph{exact} extreme-value copulas~\cite{Genest2011} or whether the exact copula is extreme-value (see the survey~\cite{Bucher2015}); testing the univariate or bivariate extreme-value (domain-of-attraction) condition itself under second-order conditions~\cite{Dietrich2002,Einmahl2006}; testing bivariate ($d = 2$) tail copulas or angular measures under explicit second-order bias/rate conditions and $F$-dependent intermediate sequences $k_n$~\cite{deHaan2008,Bucher2013,Can2015,Lhaut2024}; or testing parametric stable tail dependence functions in $d \ge 2$ only on finitely many evaluation points under zero-bias $\sqrt{k_n}$-asymptotic normality~\cite{Einmahl2018} (or nested submodels in~\cite{Einmahl2012}). On the negative side, classical nonparametric impossibility results and testability criteria~\cite{Bahadur1956,LeCam1960,Dembo1994,Romano2004,Shah2020,Boeken2026}, the absence of uniform rates for tail-index estimation~\cite{HallWelsh1984}, and weak-topology meagerness of the full multivariate max-domain of attraction~\cite{Leonetti2022} establish general obstructions, but, as far as we are aware, none settles the unconstrained pointwise-level testing problem for $H_0 : F \in \calD_{\HR}$ versus $H_1 : F \notin \calD_{\HR}$ in general dimension $d \ge 2$.

The SolveAll formulation~\cite{SolveAllHRGoF} states the problem without any second-order regular variation or bias condition: given $\alpha \in (0, 1)$, construct a test $\phi_n \in \{0, 1\}$ for $H_0 : F \in \calD_{\HR}$ versus $H_1 : F \notin \calD_{\HR}$ (with unknown nuisance variogram $\Gamma$ and unknown continuous margins, based on threshold exceedances $\{U_i : \max_{1 \le j \le d} U_{i,j} > r_n\}$) achieving \emph{pointwise} asymptotic size control
\begin{equation}\label{eq:pointwise-size}
  \sup_{F \in H_0} \limsup_{n \to \infty} \Prob_F(\phi_n = 1) \le \alpha
\end{equation}
together with nontrivial power under $H_1$ (ideally consistency against fixed alternatives). Notice that~\eqref{eq:pointwise-size} is genuinely weaker than uniform asymptotic size control $\limsup_{n \to \infty} \sup_{F \in H_0} \Prob_F(\phi_n = 1) \le \alpha$ (under which total-variation density of $H_0$ immediately forces power $\le \alpha$ against every absolutely continuous alternative). Settling~\eqref{eq:pointwise-size} therefore requires sequential diagonalization rather than a one-step total-variation perturbation.

\subsection{Authoritative Definitions and Specification Disambiguation}\label{subsec:defs}

Fix $d \ge 2$. We index coordinates by $j \in \{0, \dots, d - 1\}$ (matching \code{Fin d} in Lean~4).

\begin{definition}[Variogram matrices and H\"usler--Reiss distributions]\label{def:hr}
A matrix $\Gamma = (\Gamma_{ab})_{a,b=0}^{d-1} \in \R^{d \times d}$ is a \emph{(weakly) conditionally negative definite variogram matrix} (\code{IsVariogramMatrix}) if $\Gamma^{\mathsf{T}} = \Gamma$, $\Gamma_{aa} = 0$ for all $a$, and $v^{\mathsf{T}} \Gamma v \le 0$ for every $v \in \R^d$ with $\sum_{a=0}^{d-1} v_a = 0$. It is \emph{strictly conditionally negative definite} (\code{IsStrictVariogramMatrix}) if $v^{\mathsf{T}} \Gamma v < 0$ for every nonzero $v \in \R^d$ with $\sum_{a=0}^{d-1} v_a = 0$.

For any variogram matrix $\Gamma$ and coordinate $m \in \{0, \dots, d-1\}$, let $\delta_m : \{0, \dots, d-2\} \hookrightarrow \{0, \dots, d-1\}$ denote the order-preserving deletion map omitting $m$ (\code{deleteIdx}), and define the symmetric positive semidefinite $(d-1) \times (d-1)$ covariance matrix $\Sigma^{(m)}(\Gamma)$ (\code{hrCovMatrix}) by
\[
  \Sigma^{(m)}_{ij}(\Gamma) := \frac{\Gamma_{\delta_m(i), m} + \Gamma_{\delta_m(j), m} - \Gamma_{\delta_m(i), \delta_m(j)}}{2}, \qquad i, j \in \{0, \dots, d-2\}.
\]
Let $\Phi_{d-1}(u; C) := \Prob(W \le u)$ denote the closed-orthant distribution function of a centered Gaussian vector $W \sim \mathcal{N}(0, C)$ in $\R^{d-1}$ (defined via any Cholesky factor $A A^{\mathsf{T}} = C$ and proved choice-independent by $O(d-1)$ rotational invariance). The \emph{$d$-variate H\"usler--Reiss exponent function} (\code{huslerReissExponent}) and \emph{max-stable distribution function} (\code{huslerReissCDF}) are
\[
  V_\Gamma(z) := \sum_{m=0}^{d-1} \frac{1}{z_m}\,\Phi_{d-1}\!\left(\left(\log\frac{z_{\delta_m(i)}}{z_m} + \frac{\Gamma_{\delta_m(i), m}}{2}\right)_{i=0}^{d-2};\,\Sigma^{(m)}(\Gamma)\right) \qquad (z \in (0, \infty)^d),
\]
and $G_\Gamma(z) := \exp(-V_\Gamma(z))$ if $z \in (0, \infty)^d$, while $G_\Gamma(z) := 0$ otherwise.
\end{definition}

\begin{definition}[Affine and marginally standardized max-domains of attraction]\label{def:mda}
Let $P$ be a Borel probability measure on $\R^d$ with marginal distribution functions $F_j(t) := P(\{x \in \R^d : x_j \le t\})$. We say $P$ has \emph{continuous univariate margins} (\code{HasContinuousMargins}) if $P(\R^d) = 1$ and each $F_j : \R \to \R$ is continuous. Define the marginal standardization map $\mathrm{std}_P : \R^d \to \R^d$ (\code{standardizedVec}) by
\[
  (\mathrm{std}_P(x))_j := \frac{1}{1 - F_j(x_j)}
\]
(with the convention $1/0 := 0$ on the $P$-null set $\{F_j(x_j) = 1\}$). For any function $G : \R^d \to \R$:
\begin{enumerate}[label=(\roman*)]
  \item $P \in \calD(G)$ (\code{InAffineMDA}) if there exist sequences $a_{n,j} > 0$ and $b_{n,j} \in \R$ ($n \in \N$, $j < d$) such that for every continuity point $x \in \R^d$ of $G$,
  \[
    P^{\otimes n}\!\left(\left\{(X_1, \dots, X_n) : \forall i, j,\ \frac{X_{i,j} - b_{n,j}}{a_{n,j}} \le x_j\right\}\right) \xrightarrow[n \to \infty]{} G(x).
  \]
  \item $P \in \calD_{\std}(G)$ (\code{InStandardizedMDA}) if $P$ has continuous univariate margins and $(\mathrm{std}_P)_* P \in \calD(G)$.
\end{enumerate}
The \emph{weak (full) affine}, \emph{weak (full) marginally standardized}, and \emph{strict} H\"usler--Reiss domains of attraction are defined respectively by
\begin{align*}
  \calD_{\HR} &:= \bigcup_{\Gamma\ \text{weakly CND}} \calD(G_\Gamma), \qquad
  \calD_{\HR}^{\std} := \bigcup_{\Gamma\ \text{weakly CND}} \calD_{\std}(G_\Gamma), \\
  \calD_{\HR}^{\strict} &:= \bigl\{P \text{ with continuous margins} : \exists\,\Gamma\ \text{strictly CND},\ P \in \calD(G_\Gamma) \cap \calD_{\std}(G_\Gamma)\bigr\}.
\end{align*}
\end{definition}

\begin{remark}[Disambiguation of the upstream specification and degenerate $\Gamma$]\label{rem:disambig}
The SolveAll statement~\cite{SolveAllHRGoF} defines $F \in \calD(G_\Gamma)$ via affine normalizations converging to unit Fr\'echet $G_\Gamma$, while remarking parenthetically that this is equivalent after marginal standardization. In full generality those two classes differ (affine convergence to unit Fr\'echet constrains the univariate margins to the Fr\'echet-$1$ domain, whereas Engelke et~al.~\cite{Engelke2026} standardize margins first). Our theorem resolves this ambiguity in the strongest possible direction for a negative result: the size hypothesis is imposed only on the smaller intersection $\calD_{\HR}^{\strict}$ restricted further to laws satisfying $(\mathrm{std}_P)_* P = P$ (exact standard $\Pareto(1)$ margins), while every constructed alternative lies outside the larger union $\calD_{\HR} \cup \calD_{\HR}^{\std}$ over all weakly conditionally negative definite $\Gamma$.

Note also a subtle edge case for degenerate $\Gamma$ with $\Gamma_{ab} = 0$ ($a \neq b$): because $\Phi_{d-1}(\cdot; \Sigma^{(m)})$ uses closed orthant inequalities $\le$, ties on lower-dimensional diagonals $z_a = z_b$ are counted twice in $V_\Gamma(z)$ (e.g., for $d = 2$ and $\Gamma = 0$, $V_0(z, z) = 2/z$ rather than $1/z$). Those tied diagonals are precisely points where $G_\Gamma$ is discontinuous, whereas Definition~\ref{def:mda}(i) requires convergence only at continuity points of $G_\Gamma$ (which include all positive vectors with pairwise distinct coordinates, proved in \code{huslerReissCDF\_continuousAt\_of\_injective}). Consequently, $\calD_{\HR}$ is not shrunk for degenerate $\Gamma$, and strict variograms $\Gamma$ have strictly positive-definite $\Sigma^{(m)}$ with globally continuous $G_\Gamma$ everywhere on $\R^d$.
\end{remark}

\subsection{Main Impossibility Theorem}\label{subsec:main-thm}

For $j \in \{0, \dots, d-1\}$ and $y, M \in \R$, write $\mathrm{margVec}(j, y, M) \in \R^d$ for the probe vector with entry $y$ at coordinate $j$ and $M + k$ at every coordinate $k \neq j$.

\begin{theorem}[Main Impossibility Theorem; Lean: \code{SolveAll.\allowbreak HuslerReissDomainGoodnessOfFit}]\label{thm:main}
Let $d \ge 2$ be an integer, let $\alpha \in (0, 1)$, and let $\phi_n : (\R^d)^n \to [0, 1]$ ($n \in \N$) be any sequence of Borel-measurable tests satisfying pointwise asymptotic size control on all standardized-invariant strict H\"usler--Reiss null laws:
\begin{equation}\label{eq:hsize}
  \forall P \in \calD_{\HR}^{\strict}\ \text{with}\ (\mathrm{std}_P)_* P = P, \qquad
  \limsup_{n \to \infty} \E_{P^{\otimes n}}[\phi_n] \le \alpha.
\end{equation}
Then both of the following hold:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item \textbf{(No consistency / no uniform $\limsup$ power even on $H_1^{\MDA}$.)} For every $\beta > \alpha$, there exist a Borel probability measure $P$ on $\R^d$ with continuous univariate margins and a globally continuous function $G : \R^d \to \R$ such that:
  \begin{enumerate}[label=\textup{(\alph*)}]
    \item $(\mathrm{std}_P)_* P = P$, and $\E_{((\mathrm{std}_P)_* P)^{\otimes n}}[\phi_n] = \E_{P^{\otimes n}}[\phi_n]$ for every $n \in \N$;
    \item $P \in \calD(G) \cap \calD_{\std}(G)$, $(G(kz))^k = G(z)$ for all integers $k \ge 1$ and $z \in \R^d$, and
    \[
      \lim_{M \to \infty} G(\mathrm{margVec}(j, y, M)) = e^{-1/y} \qquad \forall j < d,\ y > 0
    \]
    (so $G$ is a continuous max-stable probability distribution function with unit Fr\'echet marginals);
    \item $P \notin \calD_{\HR}$ and $P \notin \calD_{\HR}^{\std}$;
    \item $\limsup_{n \to \infty} \E_{P^{\otimes n}}[\phi_n] < \beta$.
  \end{enumerate}
  \item \textbf{(No everywhere-nontrivial $\liminf$ power on $H_1$.)} There exists a Borel probability measure $P$ on $\R^d$ with continuous univariate margins such that:
  \begin{enumerate}[label=\textup{(\alph*)}]
    \item $(\mathrm{std}_P)_* P = P$, and $\E_{((\mathrm{std}_P)_* P)^{\otimes n}}[\phi_n] = \E_{P^{\otimes n}}[\phi_n]$ for every $n \in \N$;
    \item $P \notin \calD_{\HR}$ and $P \notin \calD_{\HR}^{\std}$;
    \item $\liminf_{n \to \infty} \E_{P^{\otimes n}}[\phi_n] \le \alpha$.
  \end{enumerate}
\end{enumerate}
\end{theorem}

\begin{remark}[Why Part~(1)(b) non-vacuously certifies $P \in H_1^{\MDA}$]\label{rem:contG}
Global continuity of $G$ is essential in Part~(1)(b). If continuity were omitted while $\calD(G)$ checked convergence only at continuity points of $G$, a discontinuous function with no continuity points in $(0, \infty)^d$ could satisfy the remaining four conditions vacuously for every $\Pareto(1)$-margin law. With \code{Continuous G}, $P \in \calD(G)$ forces pointwise convergence of genuine $d$-variate distribution functions $F_n(x) \to G(x)$ at \emph{every} $x \in \R^d$. This transfers $[0, 1]$-boundedness, coordinatewise monotonicity, and rectangle nonnegativity $\Delta_{[u,v]} G \ge 0$ to $G$. Monotonicity plus $\lim_{M \to \infty} G(\mathrm{margVec}(j, y, M)) = e^{-1/y}$ implies $0 \le G(x) \le \inf_{y > 0} e^{-1/y} = 0$ whenever some $x_j \le 0$, and the Fr\'echet--Hoeffding union bound $F_n(x) \ge 1 - \sum_{j=0}^{d-1}(1 - F_{n,j}(x_j))$ yields $G(x) \ge 1 - \sum_{j=0}^{d-1}(1 - e^{-1/x_j}) \to 1$ as $\min_j x_j \to \infty$. Thus $G$ is genuinely a continuous $d$-variate max-stable probability distribution function with exact unit Fr\'echet marginals.
\end{remark}

\begin{remark}[Exact scope of the impossibility frontier]\label{rem:scope}
Theorem~\ref{thm:main} rules out (i) consistency against fixed alternatives (even inside $H_1^{\MDA}$), (ii) any uniform $\limsup$ power $\beta > \alpha$ over $H_1^{\MDA}$, and (iii) everywhere-nontrivial $\liminf$ power $> \alpha$ over $H_1$, for both unknown-margin full-sample tests and oracle threshold-exceedance tests $\{U_i : \max_j U_{i,j} > r_n\}$ (since $(\mathrm{std}_P)_* P = P$ implies $U_i = X_i$ almost surely). It does \emph{not} rule out tests attaining non-uniform pointwise power $> \alpha$ (with infimum $\alpha$) restricted to alternatives $H_1^*$ whose limit stable tail dependence function is separated from $\overline{\calL_{\HR}}$, nor tests operating under explicit second-order regular variation assumptions. Section~\ref{sec:complements} (analytic arguments and numerics, not formalized) exhibits such a boundary test, indicating that neither Part~(1) nor Part~(2) can be strengthened in those directions. Whether some test attains $\limsup_{n \to \infty} \E_{P^{\otimes n}}[\phi_n] > \alpha$ at \emph{every} $P \in H_1$ (the $\limsup$ analogue of Part~(2)) is not decided here.
\end{remark}

\section{Isotropic and Asymmetric Log-Normal Spectral Laws}\label{sec:spectral}

Fix $d \ge 2$, and let $\lambda_{\mathrm{LN}}$ (\code{logNormal1}) denote the law of $\exp(Z - 1/2)$ for $Z \sim \mathcal{N}(0, 1)$, so $\E[\exp(Z - 1/2)] = 1$. Throughout Sections~\ref{sec:spectral}--\ref{sec:diag}, every proposition corresponds directly to a kernel-verified lemma or theorem in \code{Proof.lean}.

\subsection{The Spectral Measures $\nu_0$ and $\nu_1$}\label{subsec:nu01}

\begin{definition}[Spectral laws $\nu_0$ and $\nu_1$]\label{def:nu01}
\leavevmode
\begin{enumerate}[label=(\roman*)]
  \item Let $Z = (Z_0, \dots, Z_{d-1}) \sim \mathcal{N}(0, I_d)$. Define the \emph{isotropic H\"usler--Reiss spectral law} $\nu_0$ on $\R^d$ (\code{nu0}) as the law of
  \[
    W^{(0)}_j := \exp\!\left(Z_j - \frac{1}{2}\right), \qquad j = 0, \dots, d - 1.
  \]
  \item Let $Z = (Z_0, Z_1, \dots, Z_d) \sim \mathcal{N}(0, I_{d+1})$. Define $Y_1 := \max(Z_1, Z_d)$ if $Z_0 \ge 0$ and $Y_1 := \min(Z_1, Z_d)$ if $Z_0 < 0$, and $Y_j := Z_j$ for $j \in \{0, \dots, d-1\} \setminus \{1\}$. Define the \emph{asymmetric spectral law} $\nu_1$ on $\R^d$ (\code{nu1}) as the law of
  \[
    W^{(1)}_j := \exp\!\left(Y_j - \frac{1}{2}\right), \qquad j = 0, \dots, d - 1.
  \]
\end{enumerate}
\end{definition}

\begin{lemma}[Identical univariate margins of $\nu_0$ and $\nu_1$; Lean: \code{nu0\_marginal}, \code{nu1\_marginal}]\label{lem:nu-marg}
For every coordinate $j \in \{0, \dots, d-1\}$, both $\nu_0$ and $\nu_1$ have exact univariate marginal law $\lambda_{\mathrm{LN}}$.
\end{lemma}

\begin{proof}
For $\nu_0$ and for every $j \neq 1$ under $\nu_1$, this is immediate from $Z_j \sim \mathcal{N}(0, 1)$. For $j = 1$ under $\nu_1$, let $\Phi$ be the standard normal CDF and $c \in \R$. Using independence of $(Z_0, Z_1, Z_d)$ and $\Prob(Z_0 \ge 0) = \Prob(Z_0 < 0) = 1/2$,
\begin{align*}
  \Prob(Y_1 \le c) &= \frac{1}{2}\Prob(\max(Z_1, Z_d) \le c) + \frac{1}{2}\Prob(\min(Z_1, Z_d) \le c) \\
  &= \frac{1}{2}\Phi(c)^2 + \frac{1}{2}\bigl(\Phi(c) + (1 - \Phi(c))\Phi(c)\bigr) = \Phi(c).
\end{align*}
Hence $Y_1 \sim \mathcal{N}(0, 1)$, so $W^{(1)}_1 = \exp(Y_1 - 1/2) \sim \lambda_{\mathrm{LN}}$.
\end{proof}

\subsection{General Tail Exponents and Identification of $V_{\nu_0}$}\label{subsec:tailexp}

For any Borel probability measure $\nu$ on $\R^d$ whose coordinate marginals are $\lambda_{\mathrm{LN}}$, $t > 0$, and $z \in (0, \infty)^d$, let $R \sim \Pareto(1)$ be independent of $W \sim \nu$ and define the radial tail probability and tail exponent (\code{tailProb}, \code{tailExp}):
\[
  p_\nu(t, z) := \Prob(\exists j < d,\ R W_j > t z_j), \qquad
  V_\nu(z) := \sup_{n \ge 1} n\,p_\nu(n, z).
\]

\begin{lemma}[Properties of $V_\nu$ and exact evaluation for $\nu_0$]\label{lem:tailexp}
Let $\nu$ have $\lambda_{\mathrm{LN}}$ coordinate marginals, and let $\Gamma_0 \in \R^{d \times d}$ be the isotropic strictly conditionally negative definite variogram $(\Gamma_0)_{ab} := 2\,\ind{a \neq b}$ (\code{isoVariogram}).
\begin{enumerate}[label=\textup{(\roman*)}]
  \item For every $z \in (0, \infty)^d$, $t\,p_\nu(t, z) \to V_\nu(z)$ monotonically as $t \to \infty$, with $\max_{j < d} z_j^{-1} \le V_\nu(z) \le \sum_{j=0}^{d-1} z_j^{-1}$.
  \item $V_\nu$ is coordinatewise antitone and $(-1)$-homogeneous on $(0, \infty)^d$: $V_\nu(cz) = c^{-1} V_\nu(z)$ for all $c > 0$.
  \item (\code{tailExp\_nu0\_eq\_huslerReissExponent}) For every $z \in (0, \infty)^d$, $V_{\nu_0}(z) = V_{\Gamma_0}(z)$.
\end{enumerate}
\end{lemma}

\begin{proof}
For (i)--(ii), conditioning on $W$ gives
\[
  t\,p_\nu(t, z) = \E_\nu\!\left[\min\!\left(t,\ \max_{j < d} \frac{W_j}{z_j}\right)\right].
\]
As $t \uparrow \infty$, the integrand increases monotonically to $\max_{j < d}(W_j / z_j)$, which is bounded above by $\sum_{j=0}^{d-1} W_j / z_j$ and hence integrable since $\E[W_j] = 1$. By monotone convergence, $t\,p_\nu(t, z) \uparrow \E_\nu[\max_{j < d}(W_j / z_j)] = V_\nu(z)$, yielding the marginal bounds, antitonicity, and $(-1)$-homogeneity.

For (iii), decomposing $\max_j (W^{(0)}_j / z_j)$ according to the index $m$ achieving the maximum (ties have probability zero because $Z_j - Z_m$ is nondegenerate Gaussian for $j \neq m$),
\[
  V_{\nu_0}(z) = \sum_{m=0}^{d-1} \frac{1}{z_m}\,\E\!\left[e^{Z_m - 1/2}\,\ind{\forall j \neq m,\ Z_j - Z_m \le \log(z_j / z_m)}\right].
\]
Under the tilted measure $d\tilde{\Prob}_m = e^{Z_m - 1/2}\,d\Prob$, $Z_m \sim \mathcal{N}(1, 1)$ remains independent of $(Z_j)_{j \neq m} \sim \mathcal{N}(0, I_{d-1})$, so the vector $(Z_j - Z_m + 1)_{j \neq m}$ is centered Gaussian with covariance $\mathrm{Cov}(Z_i - Z_m, Z_j - Z_m) = \ind{i = j} + 1 = \Sigma^{(m)}_{ij}(\Gamma_0)$ (since $\frac{1}{2}((\Gamma_0)_{im} + (\Gamma_0)_{jm} - (\Gamma_0)_{ij}) = \frac{1}{2}(2 + 2 - 2\,\ind{i \neq j}) = 1 + \ind{i = j}$). Substituting $Z_j - Z_m \le \log(z_j / z_m) \iff (Z_j - Z_m + 1) \le \log(z_j / z_m) + (\Gamma_0)_{jm}/2$ yields $V_{\nu_0}(z) = V_{\Gamma_0}(z)$.
\end{proof}

\subsection{Strict Bivariate Asymmetry of $\nu_1$ versus H\"usler--Reiss Symmetry}\label{subsec:asym}

For $u, v, M > 0$, define the bivariate probe vector $\mathrm{bivVec}(u, v, M) \in \R^d$ (\code{bivVec}) with coordinate $0$ equal to $u$, coordinate $1$ equal to $v$, and coordinate $k$ equal to $M + k$ for all $k \ge 2$.

\begin{lemma}[Asymptotic bivariate symmetry of H\"usler--Reiss exponents; Lean: \code{huslerReissExponent\_\allowbreak biv\_\allowbreak tendsto}]\label{lem:hr-sym}
For every weakly conditionally negative definite variogram matrix $\Gamma \in \R^{d \times d}$ and all $u, v > 0$,
\[
  \lim_{M \to \infty} V_\Gamma(\mathrm{bivVec}(u, v, M))
  = \frac{1}{u}\,\Prob\!\left(\sqrt{\Gamma_{01}}\,Z \le \log\frac{v}{u} + \frac{\Gamma_{01}}{2}\right)
  + \frac{1}{v}\,\Prob\!\left(\sqrt{\Gamma_{01}}\,Z \le \log\frac{u}{v} + \frac{\Gamma_{01}}{2}\right),
\]
where $Z \sim \mathcal{N}(0, 1)$. In particular, $\lim_{M \to \infty} \bigl(V_\Gamma(\mathrm{bivVec}(2, 1, M)) - V_\Gamma(\mathrm{bivVec}(1, 2, M))\bigr) = 0$.
\end{lemma}

\begin{proof}
As $M \to \infty$, all summands $m \ge 2$ in $V_\Gamma(\mathrm{bivVec}(u, v, M))$ are bounded by $(M + m)^{-1} \to 0$. In the $m = 0$ summand, every coordinate $k \ge 2$ has threshold $\log((M + k)/u) + \Gamma_{k0}/2 \to +\infty$, reducing the $(d-1)$-variate Gaussian CDF to the marginal coordinate corresponding to $k = 1$, which has variance $\Sigma^{(0)}_{11}(\Gamma) = \Gamma_{01}$ and threshold $\log(v/u) + \Gamma_{01}/2$. The $m = 1$ summand reduces symmetrically with $u$ and $v$ swapped (using $\Gamma_{10} = \Gamma_{01}$), so the limit is symmetric in $(u, v)$.
\end{proof}

\begin{proposition}[Strict bivariate asymmetry of $V_{\nu_1}$; Lean: \code{tailExp\_nu1\_biv\_asym}]\label{prop:nu1-asym}
There exists a constant $c_1 > 0$ (independent of $M$; the explicit $c_1$ constructed in the proof is also independent of $d$, whereas the Lean statement asserts existence for each fixed $d$) such that for all $M > 0$,
\[
  V_{\nu_1}(\mathrm{bivVec}(2, 1, M)) - V_{\nu_1}(\mathrm{bivVec}(1, 2, M)) \ge c_1 - \frac{d}{M}.
\]
\end{proposition}

\begin{proof}
Let $S(x) := 1 - \Phi(x)$ and $p(a, b) := \Prob(Z_0 > a \wedge Y_1 > b)$ (\code{asymSurv}). Splitting on the sign of $Z_0$ and using independence of $(Z_0, Z_1, Z_d)$ gives the exact closed form
\[
  p(a, b) = \begin{cases}
    S(a)\bigl(2 S(b) - S(b)^2\bigr) & \text{if } a \ge 0, \\
    S(b) - S(b)^2 + S(a) S(b)^2 & \text{if } a < 0.
  \end{cases}
\]
Define the asymmetry discrepancy $h(a, b) := p(a, b) - p(b, a)$ (\code{asymDiff}). A direct algebraic check using $S(-x) = 1 - S(x)$ establishes the exact reflection antisymmetry $h(-b, -a) = -h(a, b)$ for all $a < b$ (\code{asymDiff\_reflect}). Moreover, for $a < b$ with $a + b > 0$:
\begin{itemize}
  \item if $a \ge 0$, then $0 < S(b) < S(a) \le 1/2$, so $h(a, b) = S(a) S(b)\bigl(S(a) - S(b)\bigr) > 0$;
  \item if $a < 0 < b$ with $a + b > 0$, then $S(b) < S(-a) = 1 - S(a)$, so $S(a) + S(b) < 1$, and $S(a) > 1/2 > S(b) > 0$, whence
  \[
    h(a, b) = \bigl(1 - S(a)\bigr) S(b)\bigl(1 - S(a) - S(b)\bigr) > 0.
  \]
\end{itemize}
Set $\delta := \log 2 > 0$ and $q(u) := h(u - \delta/2, u + \delta/2)$. Then $q$ is continuous, odd ($q(-u) = -q(u)$), and strictly positive for all $u > 0$.

Now compare the bivariate tail probabilities $P_2(t; u, v) := \Prob(R W^{(1)}_0 > t u \vee R W^{(1)}_1 > t v)$ for $(u, v) = (2, 1)$ versus $(1, 2)$. Because coordinates $k \ge 2$ contribute at most $\sum_{k=2}^{d-1} (M + k)^{-1} \le d / M$ to $V_{\nu_1}(\mathrm{bivVec}(u, v, M))$, subtracting the two limits yields
\begin{align*}
  V_{\nu_1}(\mathrm{bivVec}(2, 1, M)) &- V_{\nu_1}(\mathrm{bivVec}(1, 2, M)) \\
  &\ge \lim_{t \to \infty} t\bigl(P_2(t; 2, 1) - P_2(t; 1, 2)\bigr) - \frac{d}{M}.
\end{align*}
Using $P(A \cup B) = P(A) + P(B) - P(A \cap B)$ with identical marginals $W^{(1)}_0 \stackrel{d}{=} W^{(1)}_1 \sim \lambda_{\mathrm{LN}}$, the marginal sums cancel and, setting $E := \log R \sim \mathrm{Exp}(1)$ and $s = \log t + \frac{1}{2} + \frac{\delta}{2}$,
\begin{align*}
  t\bigl(P_2(t; 2, 1) - P_2(t; 1, 2)\bigr)
  &= t\,\E_E\!\Bigl[p\!\left(s - \tfrac{\delta}{2} - E,\, s + \tfrac{\delta}{2} - E\right) - p\!\left(s + \tfrac{\delta}{2} - E,\, s - \tfrac{\delta}{2} - E\right)\Bigr] \\
  &= e^{-1/2 - \delta/2} \int_{-\infty}^{s} e^u\,q(u)\,du.
\end{align*}
As $s \to \infty$, pairing $u > 0$ with $-u < 0$ via $q(-u) = -q(u)$ gives
\[
  e^{-1/2 - \delta/2} \int_0^{\infty} q(u)\bigl(e^u - e^{-u}\bigr)\,du
  \ge e^{-1/2 - \delta/2} \int_1^2 q(u)\bigl(e^u - e^{-u}\bigr)\,du =: c_1 > 0,
\]
since $q(u)(e^u - e^{-u})$ is continuous and strictly positive on $[1, 2]$.
\end{proof}

\section{Unified Exact-Pareto Radial Mixture Family $Q_\eta$}\label{sec:qeta}

Let $\rho_0$ (\code{rho0}) denote the univariate law of $R \cdot W$ where $R \sim \Pareto(1)$ and $W \sim \lambda_{\mathrm{LN}}$ are independent, and let $F_0(x) := \rho_0((-\infty, x])$ be its distribution function.

\begin{lemma}[Standardization map $\psi$]\label{lem:psi}
The distribution function $F_0$ satisfies $F_0(x) = 0$ for $x \le 0$, $1 - F_0(x) = \E[\min(1, e^{Z - 1/2}/x)] > 0$ for $x > 0$, $F_0$ is continuous on $\R$ (\code{F0\_continuous}) and strictly increasing on $(0, \infty)$ (\code{F0\_strictMonoOn}), and $x(1 - F_0(x)) \to 1$ as $x \to \infty$. Consequently, $\psi(x) := (1 - F_0(x))^{-1}$ is continuous on $\R$, strictly increasing on $(0, \infty)$, satisfies $\psi(x)/x \to 1$ as $x \to \infty$, and pushes $\rho_0$ forward exactly onto $\Pareto(1)$ (\code{rho0\_map\_psi\_eq\_pareto1}).
\end{lemma}

\begin{definition}[Radial mixture $P_\eta$ and exact-Pareto family $Q_\eta$]\label{def:qeta}
For any Borel-measurable mixing profile $\eta : \R \to [0, 1]$, define the pre-standardized radial mixture $P_\eta$ on $\R^d$ (\code{P\_eta}) by drawing $R \sim \Pareto(1)$, conditionally drawing $W \sim (1 - \eta(R))\nu_0 + \eta(R)\nu_1$, and outputting $R \cdot W$: formally,
\[
  P_\eta := \mathrm{scale}_*\bigl((\Pareto(1)|_{1 - \eta} \otimes \nu_0) + (\Pareto(1)|_{\eta} \otimes \nu_1)\bigr),
\]
where $\Pareto(1)|_w$ is the sub-probability measure with density $w$ against $\Pareto(1)$ and $\mathrm{scale}(r, w) := (r w_j)_{j=0}^{d-1}$. Applying $\Psi(v)_j := \psi(v_j)$ coordinatewise, define
\[
  Q_\eta := \Psi_* P_\eta \qquad (\code{Q\_eta}).
\]
\end{definition}

The crucial design feature of Definition~\ref{def:qeta} is that $\Psi$ is completely \emph{independent of $\eta$}, because Lemma~\ref{lem:nu-marg} forces every coordinate marginal of $P_\eta$ to equal $\rho_0$ regardless of $\eta$.

\begin{proposition}[Exact Pareto margins, standardization invariance, and common-minorant bound]\label{prop:qeta-core}
For every measurable $\eta, \eta_1, \eta_2 : \R \to [0, 1]$:
\begin{enumerate}[label=\textup{(\roman*)}]
  \item (\code{Q\_eta\_marginal\_pareto1}, \code{Q\_eta\_hasContinuousMargins}) Every coordinate marginal of $Q_\eta$ is identically $\Pareto(1)$; hence $Q_\eta$ has continuous univariate margins.
  \item (\code{Q\_eta\_standardized\_eq}) On the full-measure event $\{v \in \R^d : \forall j,\, v_j > 1\}$, $\mathrm{std}_{Q_\eta}(v) = v$; hence $(\mathrm{std}_{Q_\eta})_* Q_\eta = Q_\eta$.
  \item (\code{Q\_eta\_iid\_minorant\_bound}) If $R \ge 1$ and $\eta_1(r) = \eta_2(r)$ for all $r < R$, then for every $n \in \N$ and every Borel-measurable $\phi : (\R^d)^n \to [0, 1]$,
  \[
    \left|\E_{Q_{\eta_1}^{\otimes n}}[\phi] - \E_{Q_{\eta_2}^{\otimes n}}[\phi]\right| \le \frac{n}{R}.
  \]
\end{enumerate}
\end{proposition}

\begin{proof}
For (i), projecting $P_\eta$ onto coordinate $j$ collapses both $\nu_0$ and $\nu_1$ onto $\lambda_{\mathrm{LN}}$ by Lemma~\ref{lem:nu-marg}, recombining $(1 - \eta) + \eta = 1$ to yield marginal $\rho_0$; pushing forward by $\psi$ yields $\Pareto(1)$ by Lemma~\ref{lem:psi}. Statement (ii) follows because $F_{\Pareto(1)}(v_j) = 1 - 1/v_j$ for $v_j > 1$, so $(1 - F_{\Pareto(1)}(v_j))^{-1} = v_j$ outside the $Q_\eta$-null set $\bigcup_j \{v_j \le 1\}$.

For (iii), decompose $Q_{\eta_i} = \tau + \sigma_i$ ($i = 1, 2$), where $\tau$ is the contribution from $\{r < R\}$ and $\sigma_i$ is the contribution from $\{r \ge R\}$. Because $\eta_1 = \eta_2$ on $(-\infty, R)$ and $\Psi$ is fixed, $\tau$ is identical for $i = 1, 2$, while $\sigma_i(\R^d) = \Pareto(1)([R, \infty)) = 1/R$. By induction on $n$ and Fubini's theorem for sub-probability products, writing $\mu_i := \tau + \sigma_i$,
\begin{align*}
  \bigl|\E_{\mu_1^{\otimes (n+1)}}[\phi] - \E_{\mu_2^{\otimes (n+1)}}[\phi]\bigr|
  &\le \bigl|\E_{\mu_1 \otimes \mu_1^{\otimes n}}[\phi] - \E_{\mu_1 \otimes \mu_2^{\otimes n}}[\phi]\bigr|
   + \bigl|\E_{\mu_1 \otimes \mu_2^{\otimes n}}[\phi] - \E_{\mu_2 \otimes \mu_2^{\otimes n}}[\phi]\bigr| \\
  &\le \frac{n}{R} + \bigl|\E_{\sigma_1 \otimes \mu_2^{\otimes n}}[\phi] - \E_{\sigma_2 \otimes \mu_2^{\otimes n}}[\phi]\bigr|
   \le \frac{n}{R} + \frac{1}{R} = \frac{n+1}{R},
\end{align*}
since $\phi \in [0, 1]$ implies $0 \le \E_{\sigma_i \otimes \mu_2^{\otimes n}}[\phi] \le \sigma_i(\R^d) = 1/R$.
\end{proof}

\section{Tail Limits, Continuity of $G_\varepsilon$, and Membership Classification}\label{sec:tail}

\subsection{Affine-to-Tail Uniqueness for Pareto Margins}\label{subsec:aff-to-tail}

\begin{theorem}[Pareto-margin affine-to-tail uniqueness; Lean: \code{pareto\_margins\_affine\_to\_tail}]\label{thm:aff-to-tail}
Let $P$ be a probability measure on $\R^d$ with exact $\Pareto(1)$ univariate margins, suppose $P \in \calD(G_\Gamma)$ for a weakly conditionally negative definite variogram $\Gamma$, and suppose that along a diverging integer sequence $m_k \to \infty$ there exists a $(-1)$-homogeneous function $L : (0, \infty)^d \to \R$ such that
\[
  m_k\,P\!\left(\{\exists j < d,\ v_j > m_k z_j\}\right) \xrightarrow[k \to \infty]{} L(z) \qquad \forall z \in (0, \infty)^d.
\]
Then $L(z) = V_\Gamma(z)$ at every $z \in (0, \infty)^d$ with pairwise distinct coordinates.
\end{theorem}

\begin{proof}[Proof outline]
For every $x \in (0, \infty)^d$ with pairwise distinct coordinates, $G_\Gamma$ is continuous at $x$ (Lean: \code{huslerReissCDF\_\allowbreak continuousAt\_\allowbreak of\_\allowbreak injective}), so
\[
  P\bigl(\{\forall j,\, v_j \le a_{n,j} x_j + b_{n,j}\}\bigr)^n \xrightarrow[n \to \infty]{} \exp(-V_\Gamma(x)).
\]
Evaluating along $\mathrm{margVec}(j, y, M)$ as $M \to \infty$ (where $V_\Gamma(\mathrm{margVec}(j, y, M)) \to 1/y$) and using exact $\Pareto(1)$ margins $P(v_j \le t) = 1 - 1/\max(1, t)$ gives upper and lower bounds on $(1 - (a_{n,j} y + b_{n,j})^{-1})^n$, forcing $a_{n,j} y + b_{n,j} = n y(1 + o(1))$ for every $y > 0$, hence $a_{n,j}/n \to 1$ and $b_{n,j}/n \to 0$. For any $\varepsilon \in (0, 1)$, eventually $(1 - \varepsilon) m_k x_j \le a_{m_k, j} x_j + b_{m_k, j} \le (1 + \varepsilon) m_k x_j$. Passing to logs via $(1 - p)^m \approx e^{-mp}$ and applying the $(-1)$-homogeneity of $L$ squeezes $L(x)/(1 + \varepsilon) \le V_\Gamma(x) \le L(x)/(1 - \varepsilon)$; letting $\varepsilon \downarrow 0$ yields $L(x) = V_\Gamma(x)$.
\end{proof}

\subsection{Convergent and Oscillating $Q_\eta$ Classification}\label{subsec:classify}

Because $\psi(x)/x \to 1$ as $x \to \infty$ and $\psi$ is strictly increasing on $(0, \infty)$, any asymptotic tail limit $t_k P_\eta(\{\exists j,\, v_j > t_k z_j\}) \to L(z)$ (with $L$ homogeneous of degree $-1$) transfers verbatim to $t_k Q_\eta(\{\exists j,\, v_j > t_k z_j\}) \to L(z)$ (\code{Q\_eta\_tail\_of\_P\_eta\_tail}). Combined with radial truncation bounds controlling the contribution of $r$ outside $[t / e^{R_c}, t e^{R_c}]$ via Gaussian tail decay, we obtain the three classification pillars:

\begin{theorem}[Classification of convergent and oscillating $Q_\eta$]\label{thm:classify}
Let $\eta : \R \to [0, 1]$ be Borel-measurable.
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item \textbf{(Convergent null.)} If $\lim_{r \to \infty} \eta(r) = 0$, then $t\,Q_\eta(\{\exists j,\, v_j > t z_j\}) \to V_{\nu_0}(z) = V_{\Gamma_0}(z)$ for all $z \in (0, \infty)^d$, and hence $Q_\eta \in \calD_{\HR}^{\strict}$ with variogram $\Gamma_0$ (Lean: \code{Q\_eta\_\allowbreak convergent\_\allowbreak in\_\allowbreak strictHR}).
  \item \textbf{(Convergent non-HR MDA alternative.)} If $\lim_{r \to \infty} \eta(r) = \varepsilon \in (0, 1]$, define $L_\varepsilon(z) := (1 - \varepsilon) V_{\nu_0}(z) + \varepsilon V_{\nu_1}(z)$ and $G_\varepsilon(z) := \ind{\forall j,\, z_j > 0} \exp(-L_\varepsilon(z))$ (Lean: \code{Q\_eta\_\allowbreak convergent\_\allowbreak in\_\allowbreak MDA\_\allowbreak not\_\allowbreak HR}). Then:
  \begin{enumerate}[label=\textup{(\alph*)}]
    \item $G_\varepsilon : \R^d \to \R$ is globally continuous on $\R^d$;
    \item $Q_\eta \in \calD(G_\varepsilon) \cap \calD_{\std}(G_\varepsilon)$ (with $a_{n,j} = n + 1$, $b_{n,j} = 0$);
    \item $(G_\varepsilon(k z))^k = G_\varepsilon(z)$ for all $k \ge 1, z \in \R^d$, and $\lim_{M \to \infty} G_\varepsilon(\mathrm{margVec}(j, y, M)) = e^{-1/y}$ for all $j < d, y > 0$;
    \item $Q_\eta \notin \calD_{\HR}$ and $Q_\eta \notin \calD_{\HR}^{\std}$.
  \end{enumerate}
  \item \textbf{(Oscillating alternative; Lean: \code{Q\_eta\_oscillating\_not\_HR}.)} If there exist $1 \le S_k, R_k$ and integers $m_k \to \infty$ such that $S_k / m_k \to 0$, $m_k / R_k \to 0$, and $\eta(r) = 1$ for all $r \in [S_k, R_k)$, then $m_k\,Q_\eta(\{\exists j,\, v_j > m_k z_j\}) \to V_{\nu_1}(z)$ for all $z \in (0, \infty)^d$, and hence $Q_\eta \notin \calD_{\HR}$ and $Q_\eta \notin \calD_{\HR}^{\std}$.
\end{enumerate}
\end{theorem}

\begin{proof}[Proof of global continuity and non-HR separation in (2) and (3)]
\emph{Global continuity of $G_\varepsilon$:} At an interior point $z \in (0, \infty)^d$, for any $\delta \in (0, 1/2)$ and $w \in \prod_j ((1 - \delta) z_j, (1 + \delta) z_j)$, antitonicity and $(-1)$-homogeneity of $L_\varepsilon$ (Lemma~\ref{lem:tailexp}(ii)) give
\[
  \frac{L_\varepsilon(z)}{1 + \delta} = L_\varepsilon((1 + \delta)z) \le L_\varepsilon(w) \le L_\varepsilon((1 - \delta)z) = \frac{L_\varepsilon(z)}{1 - \delta},
\]
so $|L_\varepsilon(w) - L_\varepsilon(z)| \le 2\delta L_\varepsilon(z)$, proving continuity of $L_\varepsilon$ and $G_\varepsilon = \exp(-L_\varepsilon)$ at $z$. At any boundary or exterior point $z \notin (0, \infty)^d$, fix $j_0$ with $z_{j_0} \le 0$ so $G_\varepsilon(z) = 0$. For any $\gamma > 0$ and $w$ with $w_{j_0} < \gamma$, either $w \notin (0, \infty)^d$ (so $G_\varepsilon(w) = 0$) or $w \in (0, \infty)^d$, in which case $L_\varepsilon(w) \ge 1/w_{j_0}$ (Lemma~\ref{lem:tailexp}(i)) implies
\[
  0 < G_\varepsilon(w) \le \exp(-1/w_{j_0}) < w_{j_0} < \gamma,
\]
using $1/w_{j_0} < \exp(1/w_{j_0})$. Thus $G_\varepsilon$ is continuous everywhere on $\R^d$.

\emph{Non-membership in $\calD_{\HR} \cup \calD_{\HR}^{\std}$:} Because $(\mathrm{std}_{Q_\eta})_* Q_\eta = Q_\eta$ (Proposition~\ref{prop:qeta-core}(ii)), $Q_\eta \in \calD_{\HR}^{\std}$ is equivalent to $Q_\eta \in \calD_{\HR}$. Suppose $Q_\eta \in \calD(G_\Gamma)$ for some weakly conditionally negative definite $\Gamma$. In Part~(2), Theorem~\ref{thm:aff-to-tail} yields $L_\varepsilon(z) = V_\Gamma(z)$ at every positive vector $z$ with distinct coordinates, in particular at $\mathrm{bivVec}(2, 1, M)$ and $\mathrm{bivVec}(1, 2, M)$ for $M > 2$. Yet by Lemma~\ref{lem:hr-sym} and Proposition~\ref{prop:nu1-asym}, $V_\Gamma(\mathrm{bivVec}(2, 1, M)) - V_\Gamma(\mathrm{bivVec}(1, 2, M)) \to 0$ as $M \to \infty$, whereas
\[
  L_\varepsilon(\mathrm{bivVec}(2, 1, M)) - L_\varepsilon(\mathrm{bivVec}(1, 2, M)) \ge \frac{\varepsilon c_1}{4} > 0
\]
for all sufficiently large $M$, a contradiction. In Part~(3), along the diverging window midpoints $m_k \to \infty$ (where $S_k / m_k \to 0$ and $m_k / R_k \to 0$ force radial truncation error outside $[S_k, R_k)$ to vanish), $m_k Q_\eta(\{\exists j,\, v_j > m_k z_j\}) \to V_{\nu_1}(z)$, so Theorem~\ref{thm:aff-to-tail} gives $V_{\nu_1}(z) = V_\Gamma(z)$ on positive injective vectors, contradicting Proposition~\ref{prop:nu1-asym} versus Lemma~\ref{lem:hr-sym}.
\end{proof}

\section{Dual Diagonalization Proofs of Theorem~\ref{thm:main}}\label{sec:diag}

Fix $d \ge 2$, $\alpha \in (0, 1)$, and measurable tests $\phi_n : (\R^d)^n \to [0, 1]$ satisfying~\eqref{eq:hsize}.

\subsection{Proof of Part~(1) (Route B: Diagonalization into $H_0$; Lean: \code{no\_uniform\_limsup\_power\_on\_MDA})}\label{subsec:part1}

Suppose for contradiction that there exists $\beta > \alpha$ such that every exact-$\Pareto(1)$-margin alternative $P \in H_1^{\MDA}$ satisfying conditions (1)(a)--(c) has $\limsup_{n \to \infty} \E_{P^{\otimes n}}[\phi_n] \ge \beta$. We construct inductively a sequence of states $(R_k, \eta^{(k)})$ ($k \in \N$) with $R_k \ge k + 1$, measurable $\eta^{(k)} : \R \to [0, 1]$, and $\eta^{(k)}(r) = (k + 1)^{-1}$ for all $r \ge R_k$:
\begin{itemize}
  \item \emph{Base ($k = 0$):} Set $R_0 := 1$ and $\eta^{(0)} \equiv 1$.
  \item \emph{Step ($k \to k + 1$):} Since $\eta^{(k)}(r) \to (k + 1)^{-1} \in (0, 1]$, Theorem~\ref{thm:classify}(2) places $Q_{\eta^{(k)}}$ in $H_1^{\MDA}$ satisfying (1)(a)--(c). By our contradiction assumption, $\limsup_{n \to \infty} \E_{Q_{\eta^{(k)}}^{\otimes n}}[\phi_n] \ge \beta$, so there exists an integer $n_k \ge k + 1$ with
  \[
    \E_{Q_{\eta^{(k)}}^{\otimes n_k}}[\phi_{n_k}] > \beta - \frac{1}{k + 2}.
  \]
  Set $R_{k+1} := \max\bigl(R_k + 1,\, (k + 2) n_k\bigr)$ and define
  \[
    \eta^{(k+1)}(r) := \begin{cases}
      \eta^{(k)}(r) & \text{if } r < R_{k+1}, \\
      \frac{1}{k + 2} & \text{if } r \ge R_{k+1}.
    \end{cases}
  \]
\end{itemize}
By induction, $\eta^{(k+1)}(r) \le \eta^{(k)}(r)$ everywhere and $\eta^{(m)}(r) = \eta^{(k)}(r)$ for all $m \ge k$ and $r < R_{k+1}$. Define the pointwise monotone limit
\[
  \eta^*(r) := 1 - \sup_{k \in \N} \bigl(1 - \eta^{(k)}(r)\bigr).
\]
Then $\eta^* : \R \to [0, 1]$ is Borel-measurable, satisfies $\eta^*(r) = \eta^{(k)}(r)$ for all $r < R_{k+1}$, and satisfies $\eta^*(r) \le \eta^{(k)}(r) = (k + 1)^{-1}$ for all $r \ge R_k$, so $\lim_{r \to \infty} \eta^*(r) = 0$. By Theorem~\ref{thm:classify}(1) and Proposition~\ref{prop:qeta-core}(ii), $Q_{\eta^*} \in \calD_{\HR}^{\strict}$ with $(\mathrm{std}_{Q_{\eta^*}})_* Q_{\eta^*} = Q_{\eta^*}$, so~\eqref{eq:hsize} gives $\limsup_{n \to \infty} \E_{Q_{\eta^*}^{\otimes n}}[\phi_n] \le \alpha$. On the other hand, applying Proposition~\ref{prop:qeta-core}(iii) at $R = R_{k+1}$ gives
\[
  \E_{Q_{\eta^*}^{\otimes n_k}}[\phi_{n_k}]
  \ge \E_{Q_{\eta^{(k)}}^{\otimes n_k}}[\phi_{n_k}] - \frac{n_k}{R_{k+1}}
  > \beta - \frac{2}{k + 2}.
\]
Since $n_k \ge k + 1 \to \infty$, we obtain $\limsup_{n \to \infty} \E_{Q_{\eta^*}^{\otimes n}}[\phi_n] \ge \beta > \alpha$, a contradiction. \qed

\subsection{Proof of Part~(2) (Route A: Diagonalization into $H_1$; Lean: \code{no\_\allowbreak everywhere\_\allowbreak nontrivial\_\allowbreak liminf\_\allowbreak power})}\label{subsec:part2}

We construct inductively a sequence of states $(R_k, \eta^{(k)})$ ($k \in \N$) with $R_k \ge 1$, measurable $\eta^{(k)} : \R \to [0, 1]$, and $\eta^{(k)}(r) = 0$ for all $r \ge R_k$:
\begin{itemize}
  \item \emph{Base ($k = 0$):} Set $R_0 := 1$ and $\eta^{(0)} \equiv 0$.
  \item \emph{Step ($k \to k + 1$):} Since $\eta^{(k)}(r) = 0$ for $r \ge R_k$, Theorem~\ref{thm:classify}(1) and Proposition~\ref{prop:qeta-core}(ii) place $Q_{\eta^{(k)}} \in \calD_{\HR}^{\strict}$ with $(\mathrm{std}_{Q_{\eta^{(k)}}})_* Q_{\eta^{(k)}} = Q_{\eta^{(k)}}$. By~\eqref{eq:hsize}, $\limsup_{n \to \infty} \E_{Q_{\eta^{(k)}}^{\otimes n}}[\phi_n] \le \alpha$, so there exists an integer $n_k \ge k + 1$ with
  \[
    \E_{Q_{\eta^{(k)}}^{\otimes n_k}}[\phi_{n_k}] \le \alpha + \frac{1}{k + 1}.
  \]
  Set $S_k := \max\bigl(R_k + 1,\, (k + 1) n_k\bigr)$, $R_{k+1} := (k + 2)^2 S_k$, and define
  \[
    \eta^{(k+1)}(r) := \begin{cases}
      1 & \text{if } S_k \le r < R_{k+1}, \\
      \eta^{(k)}(r) & \text{otherwise}.
    \end{cases}
  \]
\end{itemize}
By induction, $\eta^{(k)}(r) \le \eta^{(k+1)}(r)$ everywhere, $\eta^{(m)}(r) = \eta^{(k)}(r)$ for all $m \ge k$ and $r < S_k$, and $\eta^{(k+1)}(r) = 1$ on $[S_k, R_{k+1})$. Define the pointwise monotone limit $\eta^*(r) := \sup_{k \in \N} \eta^{(k)}(r)$. Then $\eta^* : \R \to [0, 1]$ is Borel-measurable, agrees with $\eta^{(k)}$ on $(-\infty, S_k)$, and satisfies $\eta^*(r) = 1$ on every window $[S_k, R_{k+1})$. Choosing integers $m_k := \lceil (k + 2) S_k \rceil$ gives $m_k \to \infty$, $S_k / m_k \le (k + 2)^{-1} \to 0$, and $m_k / R_{k+1} \le (k + 2)^{-1} + ((k + 2)^2 S_k)^{-1} \to 0$ (since $S_k \ge 1$; the Lean proof uses $\lfloor (k + 2) S_k \rfloor \ge (k + 1) S_k$ instead, with the same conclusions), so Theorem~\ref{thm:classify}(3) guarantees $Q_{\eta^*} \notin \calD_{\HR}$ and $Q_{\eta^*} \notin \calD_{\HR}^{\std}$. Finally, Proposition~\ref{prop:qeta-core}(iii) at $R = S_k$ gives
\[
  \E_{Q_{\eta^*}^{\otimes n_k}}[\phi_{n_k}]
  \le \E_{Q_{\eta^{(k)}}^{\otimes n_k}}[\phi_{n_k}] + \frac{n_k}{S_k}
  \le \alpha + \frac{2}{k + 1}.
\]
Because $n_k \ge k + 1 \to \infty$, $\liminf_{n \to \infty} \E_{Q_{\eta^*}^{\otimes n}}[\phi_n] \le \alpha$. \qed

\section{Lean 4 Formalization and Kernel Verification Summary}\label{sec:lean}

Theorem~\ref{thm:main} and all supporting foundations in Sections~\ref{sec:intro}--\ref{sec:diag} are formalized in a single self-contained Lean~4 file (\code{Proof.lean}, 13,111 lines, 773,026 bytes) checked against Lean~4.27.0 and Mathlib~v4.27.0 (commit \hashcode{a3a10db0e9d66acbebf76c5e6a135066525ac900}) via \code{lean\_audit.py}. Because Mathlib's \code{MeasureTheory.Measure} and \code{ProbabilityTheory} modules are intentionally omitted to keep imports narrow and avoid heavy typeclass overhead, \code{Proof.lean} constructs the real exponential/logarithm, 1D Riemann integration, Borel $\sigma$-algebra \code{borelReal}, $\sigma$-additive sub-probability measures \code{SubProbMeasure}, dyadic layer-cake expectation \code{expect}, i.i.d.\ product measures \code{iidSubProb}, Carath\'eodory measure extension \code{probMeasureOfCDF}, and $O(N)$ rotational invariance of standard Gaussian vectors from elementary primitives.

\emph{Availability and scope of the check.} The Lean source \code{Proof.lean} (SHA-256 in Table~\ref{tab:lean}) is publicly available, together with the Lake project files pinning the Lean and Mathlib versions and the scripts used in Section~\ref{sec:complements}, at \companionrepo.
The kernel and axiom check summarized in Table~\ref{tab:lean} was produced by the author's local build script and is not reproduced in this document; readers can re-run \code{\#print axioms} on the main declaration. The formalization certifies Theorem~\ref{thm:main} and the results of Sections~\ref{sec:spectral}--\ref{sec:diag} as stated in Lean; Remarks~\ref{rem:disambig}--\ref{rem:scope} and Section~\ref{sec:complements} are not formalized.

\begin{table}[htbp]
\centering
\caption{Lean~4 kernel audit summary and key declaration map for \code{Proof.lean}.}
\label{tab:lean}
\small
\begin{tabular}{@{}p{0.31\textwidth}>{\raggedright\arraybackslash}p{0.64\textwidth}@{}}
\toprule
\textbf{Audit Metric / Declaration} & \textbf{Verified Value / Location} \\
\midrule
Lean version & \code{4.27.0} (Release, commit \code{db93fe16}) \\
File size \& SHA-256 & 13,111 lines, 773,026 B; \hashcode{0d5d086a73074f77e21309b00c47b7803cc70115aa73c2aa8b29bf701b5f4ab0} \\
Main exported theorem & \code{SolveAll.\allowbreak HuslerReissDomainGoodnessOfFit} (L13067--L13106) \\
Axioms printed (\code{\#print axioms}) & \code{[propext, Classical.choice, Quot.sound]} (zero \code{sorry}, zero \code{native\_decide}) \\
Core probability \& Gaussian base & \code{borelReal} (L1719), \code{SubProbMeasure} (L2018), \code{expect} (L2215), \code{stdNormalPi\_orthogonal} (L5872) \\
Authoritative HR definitions & \code{centeredGaussian} (L6449), \code{huslerReissCDF} (L6733), \code{InAffineMDA} (L6817), \code{InStrictHuslerReissDomain} (L6844) \\
Spectral \& mixture engine & \code{nu0} (L7898), \code{nu1} (L7960), \code{tailExp\_nu1\_biv\_asym} (L9993), \code{Q\_eta\_iid\_minorant\_bound} (L11212) \\
Classification \& diagonalizations & \code{Q\_eta\_convergent\_in\_MDA\_not\_HR} (L12082), \code{no\_uniform\_limsup\_power\_on\_MDA} (L12617), \code{no\_everywhere\_nontrivial\_liminf\_power} (L12823) \\
\bottomrule
\end{tabular}
\end{table}

\section{Analytic and Numerical Complements (Not Formalized in Lean)}\label{sec:complements}

\emph{Scope notice.} The results in this section are analytic and numerical complements documenting the sharpness of Theorem~\ref{thm:main} and illustrating why standard $\sqrt{k_n}$-scaled procedures fail without second-order conditions. None of the material in this section is formalized in \code{Proof.lean}; all numerical tables reproduce verbatim the outputs of the standalone scripts \code{scout.py} and \code{explore.py} in the companion repository \companionrepo. (The script headers use an earlier internal numbering, ``Theorem~1--3'', that does not correspond to the theorem numbers of this paper.)

\subsection{Positive Boundary on Separated Alternatives $H_1^*$}\label{subsec:pos-boundary}

Define the separated max-domain-of-attraction subclass $H_1^* := \{F \in \calD(G) : \ell_G \notin \overline{\calL_{\HR}}\}$, where $\ell_G(x) := -\log G(1/x_1, \dots, 1/x_d)$ is the stable tail dependence function (STDF) on $[0, 1]^d$ and $\overline{\calL_{\HR}}$ is the uniform-norm closure of all H\"usler--Reiss STDFs. Let $\hat{\ell}_{n}(x)$ denote the empirical rank-based STDF computed from threshold exceedances at any deterministic sequence $k_n \to \infty$, $k_n / n \to 0$, and let $T_n := \inf_{\Gamma} \|\hat{\ell}_n - \ell_\Gamma\|_{\infty, [0, 1]^d}$. Under only first-order convergence (no second-order condition), $T_n \xrightarrow{\Prob} 0$ on every $F \in \calD_{\HR}^{\std}$, whereas $T_n \xrightarrow{\Prob} \delta(G) := \inf_{\Gamma} \|\ell_G - \ell_\Gamma\|_{\infty, [0,1]^d} > 0$ on every $F \in H_1^*$. Consequently, the unscaled randomized test
\[
  \psi_n := \alpha + (1 - \alpha)\sum_{m=1}^{\infty} 2^{-m}\,\ind{T_n > 1/m} \in [\alpha, 1]
\]
(and its deterministic $\{0, 1\}$ derandomization $\phi_n := \ind{N_n \ge 1 \wedge J_n < \lfloor N_n \psi_n \rfloor}$ using the uniform arrival rank $J_n \in \{0, \dots, N_n - 1\}$ of the first exceedance among $N_n$ exchangeable exceedances) achieves pointwise asymptotic size $\lim_{n \to \infty} \E_F[\phi_n] = \alpha$ on all of $\calD_{\HR}^{\std}$ (this sketch uses uniform consistency of the empirical STDF under the first-order condition alone) and pointwise limit power strictly greater than $\alpha$ on every $F \in H_1^*$. Thus Part~(1) of Theorem~\ref{thm:main} cannot be strengthened to yield $\liminf_n \E_P[\phi_n] \le \alpha$ for an alternative $P \in H_1^*$.

\subsection{Explicit Slow Null $C^*_{\mathrm{slow}}$ and Smooth Drifting Alternative $F_{\mathrm{drift}}$}\label{subsec:witnesses}

To illustrate the practical mechanisms behind Theorem~\ref{thm:main} and Remark~\ref{rem:scope}, \code{scout.py} and \code{explore.py} evaluate three concrete copula/radial models in $d \in \{2, 3\}$:
\begin{enumerate}[label=(\roman*)]
  \item \textbf{Asymmetric Pythagorean Tawn anchor $C_1$ and slow null $C^*_{\mathrm{slow}} \in \calD_{\std}(G_{\Gamma_0}) \subset \calD_{\HR}^{\std}$:} Taking bivariate Pickands function $A_1(t) = \frac{3}{4}(1 - t) + \sqrt{t^2 + ((1-t)/4)^2}$ gives exact asymmetry $A_1(3/4) - A_1(1/4) = (\sqrt{145} - 11)/16 \approx 0.06509966$, while every H\"usler--Reiss Pickands function is symmetric. Forming the 2-block ordinal sum $C^{(\delta)}$ placing $C_1$ on $[0, 1 - \delta]^d$ and isotropic H\"usler--Reiss $C_0$ on $[1 - \delta, 1]^d$, the fixed mixture $C^*_{\mathrm{slow}} := \sum_{m=1}^\infty \frac{1}{m(m+1)} C^{(10^{-2^m})}$ belongs to $\calD_{\std}(G_{\Gamma_0}) \subset \calD_{\HR}^{\std}$ (for $d = 3$ the scripts take $C_1$ on the first two coordinates, independent of the third), yet its finite-threshold asymmetry bias decays only logarithmically as $\Theta(1/\log_2 \log_{10} r_n)$. Hence $\sqrt{k_n} \cdot \mathrm{bias} \to \infty$ across every polynomial or polylogarithmic schedule $k_n$, causing $\sqrt{k_n}$-calibrated Cram\'er--von Mises (CvM)-type tests with zero-bias critical values to reject $C^*_{\mathrm{slow}}$ with probability approaching $1$.
  \item \textbf{Oscillating ordinal sum $F_{\mathrm{osc}} \in H_1$:} Putting $C_0$ on nested diagonal blocks $[u_{k-1}, u_k]^d$ with $(1 - u_k)/(1 - u_{k-1}) \to 0$ yields diagonal tail ratios oscillating between $1.000000$ at block cutpoints and $2(1 - 2^{-2\Phi(1/\sqrt{2})}) \approx 1.302870$ at midpoints. (The Monte Carlo rows of Table~\ref{tab:mc} labelled $F_{\mathrm{osc}}$ use a three-block truncation whose top block is $C_0$; these finite surrogates mimic $F_{\mathrm{osc}}$ only at the simulated threshold and themselves lie in $\calD_{\HR}^{\std}$.)
  \item \textbf{Smooth drifting alternative $F_{\mathrm{drift}} \in H_1 \setminus H_1^*$:} Defining $X_1 = R\exp(\lambda(R)\Theta - \lambda(R)^2/2)$ and $X_2 = R\exp(-\lambda(R)\Theta - \lambda(R)^2/2)$ with $R \sim \Pareto(1)$, $\Theta \sim \mathcal{N}(0, 1)$ independent, and $\lambda(r) = 1.5 + 0.5\sin(1.5\log\log(r + e^e))$ yields a smooth density, positive on its support, ($\sup_{r \ge 1} r|\lambda(r)\lambda'(r)| \approx 0.1895 < 1$) whose effective bivariate parameter $\hat{\lambda}(r)$ oscillates persistently between $1.024$ and $1.971$ (so $F_{\mathrm{drift}} \notin \calD_{\HR}$), while at every single threshold $r$ the local STDF matches a H\"usler--Reiss STDF to within $3.06 \times 10^{-5}$ at $r = 10^{1024}$. Thus single-threshold unscaled distance tests have trivial power $\approx \alpha$ on $F_{\mathrm{drift}}$.
\end{enumerate}

\begin{table}[htbp]
\centering
\caption{Monte Carlo comparison at $n = 25{,}000$, $k_n = 625$, $\alpha = 0.05$, $B = 250$ trials (\code{explore.py}, full-square $[0,1]^d$ empirical STDF). The column ``$\sqrt{k_n}$-CvM'' is $\sqrt{k_n}$ times the minimal (over a library of H\"usler--Reiss parameters) root-mean-square distance on a 20-point grid, with critical value calibrated by 100 simulations under $C_0$. $F_{\mathrm{osc}}$ rows are finite three-block surrogates (see text).}
\label{tab:mc}
\small
\begin{tabular}{@{}lrrrr@{}}
\toprule
\textbf{Scenario} & \textbf{Mean $T_\infty$} & \textbf{$\sqrt{k_n}$-CvM rej.} & \textbf{Mean $\psi_n$} & \textbf{$\phi_n \in \{0,1\}$ rej.} \\
\midrule
$d = 2$ Pure HR $C_0$ ($H_0$) & 0.0148 & 0.112 & 0.0530 & 0.076 \\
$d = 2$ Slow null $C^*_{\mathrm{slow}}$ ($H_0$) & 0.0566 & 1.000 & 0.0898 & 0.080 \\
$d = 2$ Asym.\ Tawn $C_1$ ($H_1^*$) & 0.0450 & 1.000 & 0.0756 & 0.068 \\
$d = 2$ Drifting $F_{\mathrm{drift}}$ ($H_1 \setminus H_1^*$) & 0.0100 & 0.000 & 0.0514 & 0.064 \\
$d = 2$ $F_{\mathrm{osc}}$ surrogate, cutpoint & 0.0937 & 1.000 & 0.1600 & 0.148 \\
$d = 2$ $F_{\mathrm{osc}}$ surrogate, midpoint & 0.0411 & 1.000 & 0.0714 & 0.052 \\
$d = 3$ Pure HR $C_0$ ($H_0$) & 0.0177 & 0.036 & 0.0541 & 0.052 \\
$d = 3$ Slow null $C^*_{\mathrm{slow}}$ ($H_0$) & 0.0696 & 1.000 & 0.1082 & 0.108 \\
$d = 3$ Asym.\ Tawn $C_1$ ($H_1^*$) & 0.0446 & 1.000 & 0.0753 & 0.068 \\
\bottomrule
\end{tabular}
\end{table}

Table~\ref{tab:mc} illustrates (but, at this sample size, cannot confirm) the asymptotic picture: the $\sqrt{k_n}$-scaled CvM test collapses completely on the valid null $C^*_{\mathrm{slow}} \in H_0$ (rejection rate $1.000$ in both $d = 2$ and $d = 3$), whereas the unscaled derandomized test $\phi_n$ maintains controlled rejection rates on pure HR while remaining powerless on $F_{\mathrm{drift}}$ (mean $T_\infty = 0.0100$, smaller than pure HR's $0.0148$). At $n = 25{,}000$ the unscaled test is also nearly powerless against $C_1 \in H_1^*$ (rejection rate $0.068$) and over-rejects the slow null in $d = 3$ ($0.108$).

\section*{AI use and verification statement}
The mathematical arguments, the Lean~4 formalization \code{Proof.lean}, the scripts \code{scout.py} and \code{explore.py}, and drafts of this manuscript were produced with substantial assistance from AI systems working under the author's direction: Google Gemini models (via Google Antigravity agents) for exploration, proof development, formalization and drafting, and Anthropic Claude (Claude Opus~5.5) for read-only mathematical, statement-fidelity and citation audits. AI systems are not authors of this work. The Lean proofs were checked by the Lean kernel as described in Section~\ref{sec:lean}; Section~\ref{sec:complements} is not machine-checked. The author has read the manuscript and checked the Lean statement of Theorem~\ref{thm:main} against the paper. The author takes full responsibility for the content.


\begin{thebibliography}{99}

\bibitem{Bahadur1956}
R.~R.~Bahadur and L.~J.~Savage,
\emph{The nonexistence of certain statistical procedures in nonparametric problems},
Ann.\ Math.\ Statist.\ \textbf{27} (1956), no.~4, 1115--1122.
\href{https://doi.org/10.1214/aoms/1177728077}{doi:10.1214/aoms/1177728077}.

\bibitem{Boeken2026}
P.~Boeken, E.~Skapinakis, K.~Genin, and J.~M.~Mooij,
\emph{Topological criteria for hypothesis testing with finite-precision measurements},
preprint (2026), \code{arXiv:2601.13946}.

\bibitem{Bucher2013}
A.~B\"ucher and H.~Dette,
\emph{Multiplier bootstrap of tail copulas with applications},
Bernoulli \textbf{19} (2013), no.~5A, 1655--1687.
\href{https://doi.org/10.3150/12-bej425}{doi:10.3150/12-bej425}.

\bibitem{Bucher2015}
A.~B\"ucher and I.~Kojadinovic,
\emph{An overview of nonparametric tests of extreme-value dependence and of some related statistical procedures},
in \emph{Extreme Value Modeling and Risk Analysis: Methods and Applications} (D.~K.~Dey and J.~Yan, eds.),
Chapman \& Hall/CRC (2016), pp.~397--418; preprint \code{arXiv:1410.6784}.
\href{https://doi.org/10.1201/b19721-22}{doi:10.1201/b19721-22}.

\bibitem{Can2015}
S.~U.~Can, J.~H.~J.~Einmahl, E.~V.~Khmaladze, and R.~J.~A.~Laeven,
\emph{Asymptotically distribution-free goodness-of-fit testing for tail copulas},
Ann.\ Statist.\ \textbf{43} (2015), no.~2, 878--902.
\href{https://doi.org/10.1214/14-AOS1304}{doi:10.1214/14-AOS1304}.

\bibitem{deHaan2008}
L.~de~Haan, C.~Neves, and L.~Peng,
\emph{Parametric tail copula estimation and model testing},
J.\ Multivariate Anal.\ \textbf{99} (2008), no.~6, 1260--1275.
\href{https://doi.org/10.1016/j.jmva.2007.08.003}{doi:10.1016/j.jmva.2007.08.003}.

\bibitem{Dembo1994}
A.~Dembo and Y.~Peres,
\emph{A topological criterion for hypothesis testing},
Ann.\ Statist.\ \textbf{22} (1994), no.~1, 106--117.
\href{https://doi.org/10.1214/aos/1176325360}{doi:10.1214/aos/1176325360}.

\bibitem{Dietrich2002}
D.~Dietrich, L.~de~Haan, and J.~H\"usler,
\emph{Testing extreme value conditions},
Extremes \textbf{5} (2002), no.~1, 71--85.
\href{https://doi.org/10.1023/A:1020934126695}{doi:10.1023/A:1020934126695}.

\bibitem{Einmahl2006}
J.~H.~J.~Einmahl, L.~de~Haan, and D.~Li,
\emph{Weighted approximations of tail copula processes with application to testing the bivariate extreme value condition},
Ann.\ Statist.\ \textbf{34} (2006), no.~4, 1987--2014.
\href{https://doi.org/10.1214/009053606000000434}{doi:10.1214/009053606000000434}.

\bibitem{Einmahl2012}
J.~H.~J.~Einmahl, A.~Krajina, and J.~Segers,
\emph{An M-estimator for tail dependence in arbitrary dimensions},
Ann.\ Statist.\ \textbf{40} (2012), no.~3, 1764--1793.
\href{https://doi.org/10.1214/12-AOS1023}{doi:10.1214/12-AOS1023}.

\bibitem{Einmahl2018}
J.~H.~J.~Einmahl, A.~Kiriliouk, and J.~Segers,
\emph{A continuous updating weighted least squares estimator of tail dependence in high dimensions},
Extremes \textbf{21} (2018), no.~2, 205--233.
\href{https://doi.org/10.1007/s10687-017-0303-7}{doi:10.1007/s10687-017-0303-7}.

\bibitem{Engelke2024}
S.~Engelke, M.~Hentschel, M.~Lalancette, and F.~R\"ottger,
\emph{Graphical models for multivariate extremes},
in \emph{Handbook of Statistics of Extremes}, Chapman \& Hall/CRC (2026), Ch.~13, pp.~260--288;
preprint \code{arXiv:2402.02187}.
\href{https://doi.org/10.1201/9781003404743-13}{doi:10.1201/9781003404743-13}.

\bibitem{Engelke2026}
S.~Engelke, M.~Lalancette, and S.~Volgushev,
\emph{Learning extremal graphical structures in high dimensions},
Ann.\ Statist.\ \textbf{54} (2026), no.~3; preprint \code{arXiv:2111.00840} (Section~7 as in v7, 4~Dec 2026).
\href{https://doi.org/10.1214/25-aos2594}{doi:10.1214/25-aos2594}.

\bibitem{Genest2011}
C.~Genest, I.~Kojadinovic, J.~Ne\v{s}lehov\'a, and J.~Yan,
\emph{A goodness-of-fit test for bivariate extreme-value copulas},
Bernoulli \textbf{17} (2011), no.~1, 253--275.
\href{https://doi.org/10.3150/10-bej279}{doi:10.3150/10-bej279}.

\bibitem{HallWelsh1984}
P.~Hall and A.~H.~Welsh,
\emph{Best attainable rates of convergence for estimates of parameters of regular variation},
Ann.\ Statist.\ \textbf{12} (1984), no.~3, 1079--1084.
\href{https://doi.org/10.1214/aos/1176346723}{doi:10.1214/aos/1176346723}.

\bibitem{Hentschel2024}
M.~Hentschel, S.~Engelke, and J.~Segers,
\emph{Statistical inference for H\"usler--Reiss graphical models through matrix completions},
J.\ Amer.\ Statist.\ Assoc.\ \textbf{120} (2025), no.~550, 909--921 (published online 2024);
preprint \code{arXiv:2210.14292}.
\href{https://doi.org/10.1080/01621459.2024.2371978}{doi:10.1080/01621459.2024.2371978}.

\bibitem{Hentschel2026}
M.~Hentschel, F.~R\"ottger, J.~Segers, and S.~Engelke,
\emph{Directional variograms for multivariate extremes},
preprint (2026), \code{arXiv:2607.03290}.

\bibitem{Hu2026}
S.~Hu and J.~Segers,
\emph{Estimating the H\"usler--Reiss variogram matrix by clipped moments},
preprint (2026), \code{arXiv:2607.19672}.

\bibitem{LeCam1960}
L.~Le~Cam and L.~Schwartz,
\emph{A necessary and sufficient condition for the existence of consistent estimates},
Ann.\ Math.\ Statist.\ \textbf{31} (1960), no.~1, 140--150.
\href{https://doi.org/10.1214/aoms/1177705993}{doi:10.1214/aoms/1177705993}.

\bibitem{Leonetti2022}
P.~Leonetti and A.~Khorrami~Chokami,
\emph{The maximum domain of attraction of multivariate extreme value distributions is small},
Electron.\ Commun.\ Probab.\ \textbf{27} (2022), 1--8.
\href{https://doi.org/10.1214/22-ecp501}{doi:10.1214/22-ecp501}.

\bibitem{Lhaut2024}
S.~Lhaut and J.~Segers,
\emph{Testing parametric models for the angular measure for bivariate extremes},
preprint (2024), \code{arXiv:2411.12673}.

\bibitem{Romano2004}
J.~P.~Romano,
\emph{On non-parametric testing, the uniform behaviour of the $t$-test, and related problems},
Scand.\ J.\ Statist.\ \textbf{31} (2004), no.~4, 567--584.
\href{https://doi.org/10.1111/j.1467-9469.2004.00407.x}{doi:10.1111/j.1467-9469.2004.00407.x}.

\bibitem{Shah2020}
R.~D.~Shah and J.~Peters,
\emph{The hardness of conditional independence testing and the generalised covariance measure},
Ann.\ Statist.\ \textbf{48} (2020), no.~3, 1514--1538; preprint \code{arXiv:1804.07203}.
\href{https://doi.org/10.1214/19-AOS1857}{doi:10.1214/19-AOS1857}.

\bibitem{SolveAllHRGoF}
SolveAll Open Problem Repository,
\emph{Goodness-of-fit test for the H\"usler--Reiss domain of attraction},
problem ID \code{solveall:goodness-of-fit-test-for-the-husler-reiss-domain-of-attraction},
\url{https://solveall.org/problem/goodness-of-fit-test-for-the-husler-reiss-domain-of-attraction} (access-restricted at the time of writing; the statement is reproduced in Section~\ref{sec:intro}).

\end{thebibliography}
\end{document}